\documentclass[11pt,letterpaper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,amsthm}
\usepackage[letterpaper,textwidth=5.94in,textheight=8.62in,centering,headsep=16pt]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\definecolor{ink}{RGB}{26,67,93}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Smooth local isometric embeddings of surfaces of nonnegative curvature},pdfauthor={}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{main}{Theorem}

\newtheorem{prop}{Proposition}[section]
\newtheorem{lem}[prop]{Lemma}
\newtheorem{cor}[prop]{Corollary}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\II}{\mathrm{II}}
\newcommand{\Lin}{\mathcal L}
\newcommand{\I}{\mathcal I}
\newcommand{\E}{\mathcal E}
\newcommand{\D}{\mathcal D}
\newcommand{\F}{\mathcal F}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\newcommand{\detg}{\det\nolimits_g}
\newcommand{\tr}{\operatorname{tr}}

\title[Local isometric embeddings of surfaces]{Smooth local isometric embeddings of surfaces\\ of nonnegative curvature}
\date{December 2026}
\begin{document}
\begin{abstract}
We prove that every smooth Riemannian surface of nonnegative Gaussian curvature $K$ admits a smooth local isometric embedding in Euclidean three-space. Near a zero of $K$, we construct a suitably normalized family of isometric embeddings into hyperbolic three-space of constant curvature $\kappa<0$ and show that the family extends smoothly to $\kappa=0$. More generally, we use this form of elliptic regularization to solve the prescribed determinant equation for Codazzi tensors on Riemannian surfaces. As a consequence, we show that the planar Monge--Amp\`ere equation $\det D^2w=R$ admits a smooth local convex solution whenever $R$ is a smooth nonnegative function.
\end{abstract}
\maketitle

\section{Introduction}\label{intro}

The local isometric embedding problem asks whether a smooth Riemannian surface $(\Sigma,g)$ admits a smooth isometric embedding into $\R^3$ near a given point $p$. The classical theory gives an affirmative answer when the Gaussian curvature $K$ is nonzero at $p$. The Darboux equation, elliptic for $K>0$ and hyperbolic for $K<0$, degenerates where $K=0$. We treat the case in which $K$ vanishes at $p$ but is nonnegative nearby.

\begin{main}\label{main}
Let $g$ be a smooth Riemannian metric on a surface $\Sigma$ with Gaussian curvature $K\geq0$ near $p$. There is a smooth isometric embedding of a neighborhood of $p$ into $\R^3$.
\end{main}

Under these hypotheses, Lin \cite{Lin} obtained a local $C^m$ isometric embedding for each finite $m$. In Lin's construction, however, both the embedding and its domain may depend on $m$, leaving open whether there is a $C^\infty$ embedding. Theorem~\ref{main} answers this question affirmatively, without any restriction on the order of vanishing of $K$ or the structure of its zero set.

Even if the neighborhood in Lin's construction could be chosen independently of $m$, a further difficulty would remain. A metric may admit many incongruent local embeddings. How then can we ensure that the same embedding has all the required derivatives? We shall control the bending of the surface by imposing conditions on its second fundamental form. Together with $g$, this form determines the embedding locally up to a rigid motion.

Consider, for example, the oriented Euclidean plane $(\Sigma,g)$. Given any line $\ell\subset T_p\Sigma$, choose positively oriented Cartesian coordinates $(x,t)$ centered at $p$ with the $t$-axis in the direction $\ell$. For each $c>0$ the map
\[
 (x,t)\longmapsto \big(c^{-1}\sin(cx),\,t,\,c^{-1}(1-\cos(cx))\big)
\]
is a local isometry onto a cylinder of radius $1/c$. Its first and second fundamental forms are $dx^2+dt^2$ and $c\,dx^2$, respectively. The radius determines the positive principal curvature $c$, while the direction of the rulings determines the kernel line $\ell$ of the second fundamental form at $p$. We can choose the two independently.

For a general metric with $K(p)=0$, the Gauss equation $k_1k_2=K$ forces at least one principal curvature to vanish at $p$. We seek an embedding with $k_1(p)=c>0$, as on the cylinder. Choose the first coordinate direction transverse to the proposed kernel. The first diagonal entry of the second fundamental form is then positive near $p$. We can solve the Gauss equation for the other diagonal entry by division, even where $K$ vanishes. The Codazzi equations become a boundary value problem for a family of curves that play the role of the rulings of the cylinder. Our freedom lies in how we pair the endpoints of these curves and how we prescribe the initial bending across them.

At an isolated zero of $K$ we can prescribe $c$ and $\ell$ independently, regardless of the order of vanishing. At a general zero our construction allows at most countably many exceptional lines for each $c$.

Our construction uses a geometric form of elliptic regularization. We keep $g$ fixed and replace Euclidean space by hyperbolic space of curvature $\kappa=-\mu<0$. The Gauss equation becomes
\[
 k_1k_2=K-\kappa=K+\mu .
\]
The positive right hand side makes the equation for the curves elliptic. At a zero of $K$ the ellipticity deteriorates as $\mu\downarrow0$. The key is to choose the boundary data once so that estimates of every order hold independently of $\mu$ on the same neighborhood. The resulting embeddings then converge smoothly to a Euclidean embedding. In fact they depend smoothly on the ambient curvature all the way to zero.

Let $M^3_\kappa$ denote the simply connected Riemannian space form of curvature $\kappa$. We orient $\Sigma$ locally and use the compatible unit normal. To compare the embeddings we use normal coordinates at the images of $p$, with frames induced by a fixed oriented orthonormal basis of $T_p\Sigma$ and the unit normal.

\begin{main}\label{family}
Under the hypotheses of Theorem~\ref{main}, suppose $K(p)=0$ and fix $c>0$. For all but at most countably many lines $\ell\subset T_p\Sigma$ there exist a neighborhood $\mathcal U$ of $p$, a number $\eta>0$ and a smooth family of isometric embeddings
\[
 F_\kappa:(\mathcal U,g)\longrightarrow M^3_\kappa,\qquad -\eta\leq\kappa\leq0,
\]
such that the second fundamental form of $F_0$ at $p$ is
\[
 \II_0(p)=c\,\nu^\flat\otimes\nu^\flat,
\]
where $\nu\in T_p\Sigma$ is a unit vector perpendicular to $\ell$. If $\nabla^2K$ vanishes along every open geodesic segment contained in $\{K=0\}$ near $p$, every line $\ell$ is admissible.
\end{main}

In these normal coordinates the family is smooth in $(q,\kappa)\in \mathcal U\times[-\eta,0]$ up to both endpoints. The possible exceptions arise in the choice of boundary data and may depend on $c$. If the first nonzero Taylor term of $K$ at $p$ has degree $d$, there are at most $d/2$ possible exceptions (Corollary~\ref{finite}).

\subsection{Codazzi tensors with prescribed determinant}
The second fundamental form $T$ of an isometric embedding into $M^3_\kappa$ satisfies the Gauss and Codazzi equations
\[
 \detg T=K-\kappa,\qquad \nabla_i T_{jk}=\nabla_j T_{ik},
\]
where $\detg T=\det(g^{-1}T)$. We first carry out the regularization at the level of these equations. In place of $K$ we allow any smooth nonnegative function $R$, with no relation required between $R$ and the curvature of $g$.

\begin{main}[Prescribed determinant]\label{cod}
Let $g$ be a smooth Riemannian metric on a surface $\Sigma$ and let $R$ be a smooth nonnegative function near $p\in\Sigma$ with $R(p)=0$. Fix $c>0$. For all but at most countably many lines $\ell\subset T_p\Sigma$ there exist a neighborhood $\mathcal U$ of $p$, a number $\eta>0$ and a smooth family of positive semidefinite Codazzi tensors $T_\mu$ on $\mathcal U$ satisfying
\begin{equation}\label{goal}
 \detg T_\mu=R+\mu,\qquad 0\leq\mu\leq\eta,\qquad
 T_0(p)=c\,\nu^\flat\otimes\nu^\flat ,
\end{equation}
where $\nu$ is as in Theorem~\ref{family}. If $\nabla^2R$ vanishes along every open geodesic segment contained in $\{R=0\}$ near $p$, every line $\ell$ is admissible.
\end{main}

Taking $R=K$ and $\mu=-\kappa$ in Theorem~\ref{cod} gives Theorem~\ref{family} by the fundamental theorem of surfaces. In Section~\ref{return} we verify smooth dependence on $\kappa$ up to the Euclidean limit. For the Euclidean metric every symmetric Codazzi tensor is locally a Hessian, so Theorem~\ref{cod} also gives smooth local convex solutions of the planar Monge--Amp\`ere equation with prescribed smooth nonnegative right hand side vanishing at $p$.

\begin{main}[Smooth local solvability of the planar Monge--Amp\`ere equation]\label{planar}
Let $R$ be a smooth nonnegative function near $p\in\R^2$ with $R(p)=0$. There exist an open disk $B$ centered at $p$ and a convex function $w\in C^\infty(B)$ satisfying
\[
 \det D^2w=R\qquad\text{in }B .
\]
\end{main}
\begin{proof}
This is an immediate corollary of Theorem~\ref{cod}. Indeed, for the Euclidean metric the Codazzi equations say that the rows of $T_0$ are closed one-forms. Thus on a disk about $p$ we have $T_0=DW$ for a smooth vector field $W$. Symmetry gives $W=\nabla w$, and positive semidefiniteness of $D^2w=T_0$ gives convexity.
\end{proof}

There is no restriction on the order of vanishing of $R$ or the geometry of its zero set. For instance, $R$ may be flat at $p$ and vanish quadratically along infinitely many circles shrinking to $p$ (Section~\ref{circles}). Section~\ref{planarfamily} gives the stronger conclusion with $D^2w(p)$ prescribed as in \eqref{goal} and a smooth family of solutions for the right hand sides $R+\mu$.

\subsection{Elliptic regularization and the choice of curves}
Fix $g$, $R$ and $c>0$ as in Theorem~\ref{cod}. We seek positive semidefinite Codazzi tensors $T_\mu$ with $\detg T_\mu=R+\mu$. At $\mu=0$ we want $T_0(p)$ to have nonzero eigenvalue $c$ and prescribed kernel line $\ell$. We first solve a boundary value problem with two free constants. We then choose the constants to prescribe the eigenvalue and the line, in that order. The main difficulty is to choose the data so that estimates of every order hold on a fixed neighborhood as $\mu\downarrow0$.

\smallskip
\noindent\emph{The two unknown functions.}
Take coordinates $(x,t)$ centered at $p$ with $g=dx^2+G^2dt^2$ and $G(0,0)=1$. Keep these axes fixed and consider lines $\ell$ close to the $t$-axis. For fixed $\mu$ write $T=T_\mu$. We seek $b=T_{xx}>0$ and put $U=-T_{xt}/b$. Completing the square in the determinant equation gives
\[
 T=b(dx-U\,dt)^2+\frac{G^2(R+\mu)}{b}\,dt^2 .
\]
The field $V=V_\mu=\partial_t+U\partial_x$ is conjugate to $\partial_x$ in the sense that $T(\partial_x,V)=0$. We call its integral curves \emph{conjugate curves}. Wherever $R+\mu=0$, the field $V$ spans the kernel of $T$.

Write $\ell=\R(\partial_t+\xi\partial_x)$ at $p$. Since the axes are orthonormal there, we require
\[
 T_0(p)=\frac{c}{1+\xi^2}(dx-\xi\,dt)^2,\qquad
 (T_0)_{xt}(p)=-\frac{c\xi}{1+\xi^2},\qquad
 V_0(p)=\partial_t+\xi\partial_x .
\]
Thus $b(p)=c/(1+\xi^2)$. For the $t$-axis, $(T_0)_{xt}(p)=0$ and $V_0(p)=\partial_t$. We impose these conditions only at $\mu=0$.

\smallskip
\noindent\emph{Why we can prescribe two endpoints.}
If $V$ were given, one point would already determine its integral curve. Here we determine $V$ by solving for the entire family of curves simultaneously. On a short strip we write them as
\[
 t\longmapsto (X(s,t),t),\qquad -\tau\le t\le\tau,\qquad J=X_s>0,
\]
where $s$ labels the curves and $t$ parametrizes each one. Any such family determines the field by
\[
 U(X(s,t),t)=X_t(s,t).
\]
To find $U$ at $(x,t)$, first solve $X(s,t)=x$ for the label $s$, then read off $X_t(s,t)$. Differentiation at fixed $s$ is differentiation along $V$, so
\[
 (VU)(X(s,t),t)=X_{tt}(s,t).
\]
One of the two Codazzi equations contains $VU$ and so is second order in $X$. This is the equation for which we prescribe a value of $X$ at each end.

Our first parameter $\alpha$ specifies how the endpoints are paired. For every $s$ we join
\[
 (s-\alpha\tau,-\tau)\quad\text{and}\quad(s+\alpha\tau,\tau)
\]
so that $s$ is the mean of the endpoint $x$-coordinates and $\alpha$ is the common chord slope $\Delta x/\Delta t$. Equivalently, we seek a correction $u$ to the straight chords,
\[
 X(s,t)=s+\alpha t+u(s,t),\qquad u(s,\pm\tau)=0.
\]
The endpoint conditions fix the average slope along each curve,
\[
 \alpha=\frac{1}{2\tau}\int_{-\tau}^{\tau} U(X(s,t),t)\dd t .
\]
The slope at any particular point remains to be determined. To avoid side boundaries we extend $G$ and $R$ periodically in $x$ and take $u$ periodic in~$s$.

\smallskip
\noindent\emph{A scalar equation for the family.}
Given a trial family $X$, we can also recover $b$ up to initial data. Indeed, $J_t=U_x(X(s,t),t)J$, and the first Codazzi equation takes the form
\[
 \partial_t\log\big((Gb)(X(s,t),t)J(s,t)\big)=\frac{G_t}{G}(X(s,t),t).
\]
On the left we differentiate at fixed $s$, while $G_t$ on the right is taken at fixed $x$. Our second parameter $\lambda>0$ is the initial value of $GbJ$ at $t=0$, chosen the same on every curve. Integration gives
\[
 L(s,t)=\int_0^t\frac{G_t}{G}(X(s,r),r)\dd r,\qquad
 b(X(s,t),t)=\frac{\lambda e^{L(s,t)}}{G(X(s,t),t)J(s,t)} .
\]
In particular the initial value of $b$ depends on the spacing $J$ of neighboring curves.

Substituting $U$ and $b$ into the second Codazzi equation leaves a single equation for $X$ with principal part
\[
 X_{tt}+aX_{ss},\qquad
 a(s,t)=\frac{G(X(s,t),t)^4}{\lambda^2}e^{-2L(s,t)}
         \big(R(X(s,t),t)+\mu\big).
\]
Besides the given data, the remaining terms involve only $X$, its first derivatives, $L$ and $L_s$ (Section~\ref{flow}). The $s$ derivatives couple neighboring curves in this Dirichlet problem. The factor multiplying $R(X,t)+\mu$ is bounded above and below by positive constants in the parameter ranges below. Thus for each $\mu>0$ the principal part is uniformly elliptic on the strip. At $\mu=0$ it degenerates precisely where a curve meets a zero of $R$.

\smallskip
\noindent\emph{Choosing the two constants.}
Choose $\tau>0$ sufficiently small in terms of the extended data and $c$. On this strip Proposition~\ref{strip} gives a smooth solution $X=X_{\alpha,\lambda,\mu}$ for all parameters in the ranges
\[
 |\alpha|\leq 1/4,\qquad c/2\leq\lambda\leq 2c,\qquad 0<\mu\leq1.
\]
Uniform estimates of finite order keep $X_s>1/2$ and give compactness in $C^2$. Uniqueness among the possible limits gives convergence in $C^2$ as $\mu\downarrow0$ for each trial pair $(\alpha,\lambda)$. We use these limits to choose the pair.

For the limiting family $X=X_{\alpha,\lambda,0}$, let $s_*$ be the label of the curve through $p$. Its slope $U_*$ and the spacing $J_*$ there are given by
\[
 X(s_*,0)=0,\qquad U_*=X_t(s_*,0),\qquad J_*=X_s(s_*,0).
\]
Neither $s_*=0$ nor $U_*=\alpha$ is imposed by the boundary data.

\begin{center}
\begin{tikzpicture}[x=1pt,y=1pt,font=\small,>=stealth]
  \draw[black!38] (-106,-28) -- (-106,59) (106,-28) -- (106,59);
  \draw[->,black!60] (-116,0) -- (124,0) node[right,black] {$t$};
  \draw[->,black!60] (0,-28) -- (0,62) node[above,black] {$x$};
  \node[below] at (-106,-28) {$-\tau$};
  \node[below] at (106,-28) {$\tau$};
  \draw[black!75,dash pattern=on 3pt off 2pt] (-106,-14) -- (106,54)
      node[pos=.73,sloped,above] {slope $\alpha$};
  \draw[ink,line width=1.15pt] plot[domain=-1:1,samples=81,variable=\r]
      ({106*\r},{-32*\r+66*\r*\r*\r+20*\r*\r*\r*\r});
  \draw[->,line width=.6pt] (0,0) -- (68,-20.528)
       node[right] {$V_0(p)$};
  \fill[ink] (-106,-14) circle[radius=1.65] node[left=2pt,black] {$s_*-\alpha\tau$}
             (106,54) circle[radius=1.65] node[right=2pt,black] {$s_*+\alpha\tau$};
  \fill (0,20) circle[radius=1.4] node[above left,black] {$s_*$}
        (0,0) circle[radius=1.65] node[below left=1.3pt,black] {$p$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{.91\linewidth}
\small The curve through $p$ at $\mu=0$ (vertical scale exaggerated). The dashed chord crosses $t=0$ at height $s_*$. Its slope is $\alpha$, while the slope of the tangent at $p$ is $U_*$.
\end{minipage}
\end{center}
\smallskip

Since $G(p)=1$ and $L(s_*,0)=0$, the tensor produced by the trial pair satisfies
\[
 T_0(p)=\frac{\lambda}{J_*}(dx-U_*\,dt)^2 .
\]
Its nonzero eigenvalue is $\lambda(1+U_*^2)/J_*$. For each $\alpha$ we first set this equal to $c$ by solving
\[
 \lambda=\frac{cJ_*}{1+U_*^2}.
\]
This is a fixed point equation since $J_*$ and $U_*$ themselves depend on $(\alpha,\lambda)$. In the flat example $G=1$, $R=0$ we have $X=s+\alpha t$, so $J_*=1$, $U_*=\alpha$ and $\lambda=c/(1+\alpha^2)$. In general $J_*-1$ and $U_*-\alpha$ are $O(\tau)$ in Lipschitz norm as functions of $(\alpha,\lambda)$. Hence the right hand side is a contraction in $\lambda$ (Lemma~\ref{mon}).

With $\lambda=\lambda(\alpha)$ so chosen, the same lemma shows that $U(x,t)$ increases strictly with $\alpha$ at every fixed point $(x,t)$, even though the label of the curve through that point may change. In particular $U_*$ increases continuously through a neighborhood of zero since $U_*=\alpha+O(\tau)$. We can now solve $U_*=\xi$ for a unique $\alpha$ whenever $\xi$ is sufficiently small. We next give a sufficient condition on this choice for the limit to be smooth.

\smallskip
\noindent\emph{Which directions to exclude.}
Consider the model equation $v_{tt}+(s^2v_s)_s=0$. It has solutions
\[
 v(s,t)=|s|^\gamma\sin\big(\sqrt{\gamma(\gamma+1)}\,t\big),
 \qquad \gamma>2,\quad \gamma\notin\mathbb Z,
\]
of arbitrarily high finite regularity that fail to be smooth near the origin. The coefficient of $v_{ss}$ vanishes quadratically along the entire line $s=0$. In our problem varying $\alpha$ changes the curves along which we test for such vanishing. We exclude a choice if, for some fixed $s$, $a(s,t)$ vanishes on an open interval of $t$ but $a_{ss}(s,t)$ is nonzero somewhere on that interval.

On such an interval $\mu=0$ and $R=R_x=0$ by nonnegativity. Differentiating the formula for $a$ twice in $s$ therefore gives $a_{ss}=G^2R_{xx}/b^2$. If the choice is excluded, $R_{xx}>0$ somewhere on the interval and hence at some rational time $t$ in it. Differentiating $R_x(X(s,t),t)=0$ along the curve gives
\[
 U(x,t)=-R_{xt}(x,t)/R_{xx}(x,t),\qquad x=X(s,t).
\]
For fixed $t$ the zeros of $R(\cdot,t)$ with $R_{xx}>0$ are isolated and hence countable. At each such point the displayed equality singles out at most one $\alpha$ by strict monotonicity. Taking the union over rational times excludes at most countably many $\alpha$, hence at most countably many target slopes $\xi$. Finitely many choices of axes cover all lines through $p$.

On a zero arc we have $dR=0$, so differentiation along the arc shows that its tangent is in the kernel of $\nabla^2R$. Since $\partial_x$ is transverse, the single condition $R_{xx}=0$ there is equivalent to $\nabla^2R=0$. Moreover, the curve is a geodesic up to reparametrization by the second Codazzi equation (Section~\ref{flow}). Thus if $\nabla^2R$ vanishes along all geodesic segments of zeros near $p$, one can choose the extensions so that no slopes need be excluded.

\smallskip
\noindent\emph{Estimates on a fixed strip.}
Fix one of the remaining pairs $(\alpha,\lambda)$ and return to $\mu>0$. For $m\geq2$ put $v=\partial_s^m X$ and consider the energy
\[
 \E(v)^2=\int\big(|v_t|^2+a|v_s|^2\big) .
\]
Here and below strip integrals use the measure $\dd s\dd t/(2\tau)$. Differentiating $aX_{ss}$ $m$ times in $s$ produces the term $\binom m2 a_{ss}v$. Testing against $-v$ thus requires control of $\int |a_{ss}|v^2$ with a coefficient growing quadratically in $m$. Shortening the strip at each step could leave us with no common neighborhood.

Here is where the choice of curves enters. Fix $s$ and consider the coefficients even at $\mu=0$. If a continuous function $w$ of $t$ satisfies $\int a w^2\dd t=0$, it can be nonzero only on open intervals of zeros of $a$. There $a_{ss}$ vanishes by construction, so $\int |a_{ss}|w^2\dd t=0$ as well. Compactness of the embedding $H^1_0([-\tau,\tau])\hookrightarrow C^0([-\tau,\tau])$ makes this implication quantitative, uniformly in $s$ and $\mu$ (Lemma~\ref{fiber}).

For $\mu>0$ we apply the lemma to $v$, which vanishes at both ends since the endpoint values of $X$ are affine in $s$. Integrating in $s$ gives, for every $\epsilon>0$,
\[
 \int |a_{ss}|v^2\leq \epsilon\int |v_t|^2+C_\epsilon\int a|v|^2 .
\]
Once $m$ is fixed we choose $\epsilon$ small enough to absorb the first term into $\E(v)^2$, even after multiplication by $\binom m2$. The last integral is already part of $\E(\partial_s^{m-1}X)^2$. Thus the constants may depend on $m$ while the strip stays fixed. Section~\ref{all} gives the full induction, including the terms arising from $L$. We also differentiate in $\mu$, keeping $\alpha$ and $\lambda$ fixed. Since $X_s>1/2$, we can invert $x=X(s,t)$ and recover $U$, $b$ and hence $T_\mu$ smoothly up to $\mu=0$ on one neighborhood of $p$.

\section{Previous work}\label{history}

\subsection{Local existence and regularity}
The classical local problem is settled for analytic metrics by the Janet--Cartan theorem. For smooth metrics it is settled at $K(p)\ne0$ by elliptic or hyperbolic theory, according to the sign. See Han and Hong \cite[Theorem~1.0.1, \S3.1 and Theorems~4.1.1, 4.2.1]{HH}.

The flatness of $g-dz^2$ for a height $z$ with $|\nabla z|_g<1$ gives the Darboux equation
\[
 \detg \nabla^2 z=K(1-|\nabla z|_g^2) .
\]

Lin's Main Theorem \cite[p.~213]{Lin} gives a local $C^{r-6}$ embedding for a $C^r$ metric with $K\ge0$, $r\ge10$. In the linear theory the highest order estimated depends on the small parameters \cite[Corollary~1.4, p.~224]{Lin}. The nonlinear argument fixes the desired order before choosing the scale \cite[Theorem~2.1, p.~226, and final remark, p.~230]{Lin}. See also \cite[Theorem~6.0.1 and (6.3.47), pp.~87, 107]{HH}. In particular the argument gives no common lower bound for the size of the domains as the order increases.

There are differing accounts of what follows from Lin's argument. Lin uses the word \emph{smooth} in discussing the equation \cite[p.~214, after (0.2)]{Lin}. Guan and Li \cite[p.~333]{GL}, Daskalopoulos \cite[p.~101]{Dask} and Li and Su \cite[\S3, p.~11]{LS} describe his conclusion as smooth local existence. Hong and Zuily \cite[p.~645]{HZ} explicitly point out the dependence of the domain on the order. See also \cite[\S0]{Z}. Han and Hong \cite[Notes to Ch.~6, p.~107]{HH} credit Hong and Zuily with smooth local embedding at zeros of finite order. The unrestricted smooth problem is listed as open there and in Nadirashvili and Yuan \cite[p.~320]{NY}.

The distinction also matters for the real Monge--Amp\`ere equation. Trudinger and Wang \cite[\S1]{TW} describe the results of Lin and of Hong and Zuily as local smooth solvability for nonnegative data. Hong and Zuily treat the ordinary Hessian equation $\det D^2w=f(y,w,Dw)$ in arbitrary dimension. For smooth nonnegative $f$ their Theorem~1 gives a local convex $H^s$ solution for each integer $s>\lfloor n/2\rfloor+3$ \cite[p.~645]{HZ}. The scale in their construction depends on the highest order to be estimated \cite[pp.~646, 648, 655]{HZ}.

For $f=R(y)$ their Theorems~2 and~3 give smooth convex solutions if $R$ vanishes to finite order at $p$ or if its zero set lies locally in a finite union of $C^1$ hypersurfaces \cite[pp.~645--646]{HZ}. In the first case they verify a bracket condition for the linearized operator \cite[\S3, pp.~655--657]{HZ}. The second case allows some zeros of infinite order. See also \cite[\S1, after (1.6)]{CH}. In dimension two Theorem~\ref{planar} dispenses with both hypotheses. For example, one may take $R$ to be the function $K$ constructed in Section~\ref{annuli}. It is flat at the origin and vanishes on open annuli accumulating there.

\subsection{Scope of the result}
The regularity of the metric and the sign of its curvature are distinct issues. Nadirashvili and Yuan \cite[Theorem~1.1]{NY} construct a $C^{2,1}$ metric of nonnegative curvature with no local $C^2$ embedding. A recent preprint \cite[Theorem~A and the discussion following it]{O} constructs a smooth metric admitting no local smooth immersion in three-space. Its curvature takes both signs. Neither example satisfies our hypotheses.

Global realization imposes further conditions. For smooth metrics of nonnegative curvature on $S^2$, Guan and Li \cite[Theorem, p.~332]{GL} obtained a convex $C^{1,1}$ embedding. Li and Su \cite[Theorem~1.1, p.~3]{LS} obtain a global $C^{2,1}$ embedding if the zeros are finite in number and $\nabla^2K$ is positive definite at each. Their analysis of a given locally convex $C^{1,1}$ immersion near such a zero distinguishes two cases \cite[Theorem~3.2 and proof of Theorem~1.1, pp.~12--13]{LS}. Either the mean curvature is bounded below by a positive constant almost everywhere nearby, or the second fundamental form is Lipschitz and vanishes at the point. In the first case Li and Su apply the finite type regularity theorem of Guan and Sawyer \cite[Theorem~2, p.~4582]{GS} to deduce smoothness.

To see locally how the regularity can depend on the embedding, take the homogeneous function in \cite[Remark~3.5, p.~23]{LS} as a graph $z=|y|^3$ over $\R^2$. Writing $r=|y|$, we find
\[
 g_{ij}=\delta_{ij}+9r^2y_i y_j,\qquad K=\frac{18r^2}{(1+9r^4)^2}.
\]
The graph is $C^{2,1}$ but fails to be $C^3$ at the origin, where its second fundamental form vanishes. The metric is even analytic, so it also admits an analytic local embedding by the classical theorem. Since the curvature zero is isolated, Theorem~\ref{family} gives a smooth local embedding of this same metric with principal curvatures $c$ and $0$ at the origin, for any $c>0$ and any choice of kernel line.

The use of nearby ambient geometries also has precedents. Ding and Zhang \cite[Main Theorem, p.~216]{DZ} construct local embeddings in warped products of small nonpositive sectional curvature. Shi and Tam \cite[proof of Lemma~2.2, pp.~972--974]{ST} pass from convex embeddings in hyperbolic space, with varying intrinsic metrics, to a $C^{1,1}$ Euclidean embedding along a sequence. In our elliptic regularization the intrinsic metric stays fixed and the family is smooth in the ambient curvature up to the Euclidean endpoint.

\subsection{The choice of unknown}
The algebraic parametrization of the second form below is that of Han, Hong and Lin \cite[\S2, p.~481]{HHL}. Han and Hong \cite[(3.2.6)--(3.2.7), pp.~47--48]{HH} use the variables $2U$ and $2G/b$ in our notation. They straighten the transport direction in the linearized system \cite[(3.2.17)--(3.2.19), p.~50]{HH}. Hong and Zuily follow Lin in starting with a quadratic form of rank $n-1$. Their linear corrections are periodic in the first $n-1$ variables and vanish at the two ends \cite[pp.~646--648, (2.6) on p.~652]{HZ}. See also \cite[\S6.1, pp.~89--90]{HH}.

In the planar problem the change of variables below is the classical partial Legendre transform (Section~\ref{planarfamily}). The equation for the inverse transform occurs, for instance, in Sawyer and Wheeden \cite[\S1, (1.2)]{SW}. There is also a close relation to the proof of Theorem~3 of Hong and Zuily. Write $w$ for the original potential. In the plane, on the set where $w_{xx}>0$, the last column of the cofactor matrix of $D^2w$ gives the field
\[
 -w_{xt}\partial_x+w_{xx}\partial_t
 =w_{xx}(\partial_t+U\partial_x),\qquad U=-w_{xt}/w_{xx}.
\]
For the tensor $T=D^2w$, the integral curves of their field \cite[p.~658]{HZ} are therefore the conjugate curves of Section~\ref{flow}, up to reparametrization. Hong and Zuily straighten the field and use its transversality to the covering hypersurfaces to obtain a Poincar\'e inequality with arbitrarily small constant for functions supported sufficiently close to the degeneracy set \cite[Lemma~4.1, (4.9) and (4.11), pp.~657--660]{HZ}.

Here we take the flow itself as the unknown in the nonlinear problem. This permits an exact integration of one Codazzi equation. We choose the endpoints so that if $R$ vanishes along an open arc of a limiting curve, the transverse second derivative $R_{xx}$ vanishes there too. Thus the weight on the left of \eqref{gain} vanishes on such arcs. Lemma~\ref{fiber} gives the small constant needed for absorption even when the zero set has interior. The same choice of endpoints works for every order of differentiation, including derivatives in the ambient curvature.

\section{Reduction to an equation for the conjugate curves}\label{flow}

\subsection{Bending and direction}
Take Fermi coordinates $(x,t)$ along a geodesic through $p$, with $p$ at the origin. Then
\[
 g=dx^2+G(x,t)^2dt^2,\qquad G(0,t)=1,\quad G_x(0,t)=0 .
\]
One takes a unit speed geodesic as the $t$ axis and runs unit speed geodesics perpendicular to it for time $x$. The Gauss lemma gives the asserted form of $g$ and the geodesic equation on the axis gives $G_x(0,t)=0$. The initial orthonormal frame may be any positively oriented one. See also \cite[Remark~1.1.3]{HH}.

We look for a tensor with positive bending $b=T(\partial_x,\partial_x)$. Completing the square gives the general solution of the determinant equation in the form
\begin{equation}\label{square}
 T=b(dx-U\,dt)^2+\frac{\Delta}{b}\,dt^2,\qquad
 \Delta=G^2(R+\mu).
\end{equation}
Here $\omega^2$ denotes $\omega\otimes\omega$. The fields
\[
 E=\partial_x,\qquad V=\partial_t+U\partial_x
\]
are conjugate, in the sense that $T(E,V)=0$. At a zero of $\Delta$ the field $V$ spans the kernel. We want to determine its integral curves.

Write
\[
 d=G_x/G,\qquad h=G_t/G,\qquad f(x,t,z)=GG_x+hz+2dz^2.
\]
A graph $x=x(t)$ is an unparametrized geodesic precisely when $x''=f(x,t,x')$. Indeed,
\begin{align*}
 \nabla_EE&=0,&\qquad \nabla_V E&=d(V-UE),\\
 \nabla_E V&=\nabla_V E+U_x E,&
 \nabla_V V&=(h+2dU)V+\big(VU-f(x,t,U)\big)E .
\end{align*}
Insert $E$ and $V$ in turn for $Z$ in $(\nabla_V T)(E,Z)=(\nabla_E T)(V,Z)$. The two equations are
\[
 Vb=-b(U_x+dU),\qquad
 b\big(VU-f(x,t,U)\big)=d\,\Delta/b-\partial_x(\Delta/b).
\]
Since $V\log G=h+dU$, multiplication of the bending by $G$ puts both equations in a useful form. With $F=Gb$ they read
\begin{equation}\label{transport}
 F_t+(UF)_x=hF,\qquad
 VU=f(x,t,U)-\frac{G^2}{F}\partial_x\left(\frac{\Delta}{F}\right).
\end{equation}
Where $\Delta=0$ we also have $\Delta_x=0$ by nonnegativity, so $VU=f(x,t,U)$. Thus every open arc of an integral curve of $V$ on which $\Delta$ vanishes is a geodesic up to reparametrization.

\subsection{Integration of the first Codazzi equation}
Let $s$ label the curves. Write
\[
 x=X(s,t),\qquad X_t=U(X,t),\qquad J=X_s>0 .
\]
Along a curve, $\partial_t$ at fixed $s$ acts as $V$ and $J_t=U_x(X,t)J$. Hence the first equation of \eqref{transport} says precisely that
\[
 \partial_t\big(F(X,t)J\big)=h(X,t)F(X,t)J .
\]
The value of $F(X,t)J$ at $t=0$ is free. We choose it to be a positive constant $\lambda$, the same on every curve. Thus
\begin{equation}\label{density}
 L(s,t)=\int_0^t h(X(s,r),r)\dd r,\qquad
 b(X,t)=\frac{\lambda e^L}{G(X,t)J}.
\end{equation}

Since $\partial_x$ acts as $J^{-1}\partial_s$, the second equation is now
\begin{equation}\label{div}
 X_{tt}+G^2e^{-L}\partial_s(PJe^{-L})=f(X,t,X_t),
 \qquad P(x,t)=\lambda^{-2}G(x,t)^2(R(x,t)+\mu).
\end{equation}
Functions of $(x,t)$ in a formula on the strip are evaluated at $(X(s,t),t)$. Conversely a solution of \eqref{div} with $J>0$ gives $T$ by \eqref{density} and \eqref{square}, with $U(X,t)=X_t$. All the operations leading to \eqref{div} are reversible, including at $\Delta=0$.

We shall use the following expanded form. Put
\begin{equation}\label{coef}
 A=G^2e^{-2L},\qquad a=AP,\qquad e=AP_x,\qquad q=aJ,\qquad z=X_t .
\end{equation}
Then
\begin{equation}\label{eq}
 \F(X,L):=X_{tt}+aX_{ss}+eJ^2-aJL_s-f(X,t,z)=0 .
\end{equation}
In partial derivatives such as $a_x$ we hold $L$ fixed. A subscript $s$ differentiates the full expression after substitution of $x=X(s,t)$ and $L=L(s,t)$. In particular $a_s=a_x J-2aL_s$.

\subsection{Boundary values}
The geometry is local. To avoid lateral boundary conditions we extend $G$ and $R$ periodically in $x$, with period $2\pi$, on a fixed interval of $t$ about zero. First choose a small rectangle in the chart. Multiply $R$ by a smooth cutoff in $x$, equal to one on a smaller interval, positive inside its support and flat at both ends of the support. Keep $G$ unchanged on the support and interpolate smoothly to $1$ outside, keeping $G>0$. We use the same letters for the extensions. An artificial zero of $R$ has zero Hessian. The size of this rectangle will be fixed before we choose the length of the curves.

On $\Omega_\tau=\T\times[-\tau,\tau]$, where $\T=\R/(2\pi\mathbb Z)$, seek a lift
\begin{equation}\label{boundary}
 X(s,t)=s+\alpha t+u(s,t),\qquad
 u(s,\pm\tau)=0 ,
\end{equation}
with $u$ periodic in $s$. The straight segments joining the prescribed endpoints have slope $\alpha$. Their small corrections will be determined by \eqref{eq}. We will choose $\lambda$ as a function of $\alpha$ to fix the nonzero eigenvalue of $T_0(p)$, then choose $\alpha$ to fix its kernel.

\section{Existence and uniform estimates of finite order}\label{low}

Here we take $R$ to be any smooth nonnegative function on the extended chart. The parameters range over
\begin{equation}\label{range}
 |\alpha|\leq 1/4,\qquad c/2\leq\lambda\leq 2c,\qquad 0\leq\mu\leq1.
\end{equation}
The extension of $G$ is bounded above and away from zero, and $|L|\leq \tau\norm h_\infty$ by \eqref{density}. Thus \eqref{coef} gives
\begin{equation}\label{ellipticity}
 C^{-1}\big(R(X,t)+\mu\big)\leq a
 =\lambda^{-2}G^4 e^{-2L}\big(R(X,t)+\mu\big)
 \leq C\big(R(X,t)+\mu\big).
\end{equation}
For each $\mu>0$ this gives a uniformly elliptic local principal part. To choose the direction of a curve through a fixed point we need estimates that remain valid when the lower bound tends to zero. We first obtain such estimates to a fixed finite order.

All norms on the strip use $\dd s\,\dd t/(2\tau)$ unless indicated otherwise. Write $\norm{\cdot}$ for $L^2$, $H^j$ for the Sobolev space in $s$ alone, and $D=\partial_s$. Set
\begin{equation}\label{energy}
 \E(v)^2=\norm{v_t}^2+\norm{\sqrt a\,Dv}^2,\qquad
 N_j(v)=\sum_{i=0}^j\E(D^i v).
\end{equation}
Here $a$ is evaluated at the solution or trial function in question. For a function vanishing at an end, or of mean zero in $t$, integration gives
\begin{equation}\label{small}
 \norm v_{C_t L^2_s}\leq 2\tau\norm{v_t}.
\end{equation}
The same observation with $L^1_t$ on the right will also be useful. Constants below can depend on the fixed extensions and $c$. They are independent of the parameters in \eqref{range} and of sufficiently small $\tau$ unless stated otherwise.

\begin{prop}\label{strip}
There is a $\tau_0>0$ such that for every $0<\tau\leq\tau_0$ and every $(\alpha,\lambda,\mu)$ in \eqref{range} with $\mu>0$, the problem \eqref{density}, \eqref{eq}, \eqref{boundary} has a unique smooth solution with $N_8(u)\leq1$. For fixed $\tau$ this solution depends smoothly on $(\alpha,\lambda,\mu)$ for $\mu>0$ and extends continuously in $C^2(\Omega_\tau)$ to the closed parameter box. The following bounds are uniform for $\mu>0$.
\begin{align}
 N_8(u)&\leq C\tau,\qquad
 \norm u_{C_tH^8}\leq C\tau^2,\qquad
 \norm{u_t}_{C_tH^6}\leq C\tau,\label{lowest}\\
 \norm{u_{tt}}_{C_tH^6}&+\norm{u_{ttt}}_{C_tH^4}\leq C .\label{timebound}
\end{align}
The limit solves the same problem at $\mu=0$ and satisfies the unweighted bounds, including $\norm{u_t}_{L^2_tH^8}\leq C\tau$. At fixed $\mu$, the map $(\alpha,\lambda)\mapsto u$ has Lipschitz constant at most $C\tau$ in $C^1$.
\end{prop}

\subsection{Preliminary bounds}
Suppose first that $u$ is a smooth solution with $N_8(u)\leq1$. By \eqref{small},
\[
 \norm u_{C_tH^8}\leq 2\tau,\qquad
 \norm{u_t}_{L^2_tH^8}\leq 1,\qquad
 \norm L_{C_tH^8}\leq C\tau .
\]
For the last inequality use \eqref{density} and the chain rule. In particular $1/2<J<2$ for small $\tau$. We use only elementary one-dimensional product estimates here. In a differentiated product one may put a highest derivative in $L^2_s$ and all the others in $L^\infty_s$, using $H^1(\T)\subset L^\infty(\T)$. See \cite[(4.3.1)--(4.3.10), pp.~63--64]{HH} for general estimates.

Equation \eqref{eq} bounds $u_{tt}$ in $L^1_t H^6$ since the only term quadratic in $u_t$ is $2du_t^2$ after expansion. The mean of $u_t$ in $t$ is zero. Integrating gives the stated bound on $u_t$ in $C_tH^6$. Substitution back in \eqref{eq} and one differentiation in $t$, using $L_t=h(X,t)$, give \eqref{timebound}. In particular the $C^3$ norms of $u,L$ are bounded. None of these bounds uses a positive lower bound for $a$.

\subsection{The a priori estimate}
Put $B=2eJ-aL_s$, the derivative of $eJ^2-aJL_s$ with respect to $J$. For $1\leq j\leq8$, $v=D^ju$ satisfies
\begin{equation}\label{lowcomm}
 v_{tt}+a v_{ss}+(ja_s+B)v_s-q\,\partial_s D^jL=R_j,
 \qquad \norm{R_j}\leq C .
\end{equation}
Indeed, in $D^j(a u_{ss})$ the terms with zero and one derivatives on $a$ occur on the left. All the others involve at most $j$ derivatives of $u,L$ in $s$. Differentiating $J$ or $L_s$ all $j$ times gives the two remaining terms displayed. In $D^jf$ a highest derivative of $u_t$ is bounded in $L^2_tL^2_s$ and the other factors are bounded pointwise. When $j=1$, $DX=1+Du$ contributes an additional bounded term. For $j=0$ use $u_{tt}+a u_{ss}=f-eJ^2+aJL_s$ directly.

Pair with $-v$ and integrate by parts. The drift, including the term from differentiating $a$, costs at most $C\norm v^2$, since $a_{ss},B_s$ are bounded. For the integral term use
\begin{equation}\label{qv}
 \norm{\partial_s(qv)}\leq C\big(\norm{\sqrt a\,v_s}+\norm v\big)
 \leq C\E(v).
\end{equation}
This is where the factor $a$ in $q=aJ$ matters. Moving $\partial_s$ onto $qv$ costs at most $C\tau\E(v)$ by the bound on $L$. Thus
\[
 \E(v)^2\leq C\tau^2\E(v)^2+C\tau\E(v).
\]
Summing gives $N_8(u)\leq C\tau<1/2$ on reducing $\tau$. Another application of \eqref{small} completes \eqref{lowest}.

\subsection{The linearized equation}
A variation $v$ of $X$ induces a variation $l$ of $L$ given by
\begin{equation}\label{I}
 l=\I v:=\int_0^t h_x(X(s,r),r)v(s,r)\dd r,\qquad
 \norm{\I v}\leq C\tau\norm v .
\end{equation}
For later use keep the two variations separate and write
\begin{align}
 \D(v,l)&=v_{tt}+a v_{ss}+Bv_s-q l_s+H v_t+M v+N l,\label{lin}\\
 \Lin v&=\D(v,\I v),\nonumber\\
 H&=-f_z,\qquad M=a_xu_{ss}+e_xJ^2-a_xJL_s-f_x,\nonumber\\
 N&=-2a u_{ss}-2eJ^2+2aJL_s .\nonumber
\end{align}
These are the differentials of \eqref{eq} before and after substitution of \eqref{density}. For $v$ with zero end values,
\begin{equation}\label{coerc}
 -\pair v{\Lin v}\geq\tfrac12\E(v)^2 .
\end{equation}
In fact the principal part and $Bv_s$ give $\E(v)^2+\tfrac12\int(B_s-a_{ss})v^2$ with the normalized measure. All remaining terms cost $C\tau\E(v)^2$ by \eqref{small}, \eqref{qv} and \eqref{I}. Only a uniform $C^2$ bound on $u$ was used here.

For two solutions with the same parameters and the bounds just proved, interpolate linearly between their $X$'s and compute $L$ afresh by \eqref{density} along the interpolation. The same $C^2$ bounds, up to a fixed constant, apply throughout. Integrating \eqref{coerc} along this segment with $v$ the difference proves uniqueness, since the left side integrates to zero and the right side is at least $\tfrac12\norm{v_t}^2$ throughout. Thus $v_t=0$ and the end values give $v=0$. This also proves uniqueness among $C^2$ limits with these bounds at $\mu=0$.

\subsection{Existence for positive determinant}
Fix $\mu>0$ and the boundary parameters $\alpha,\lambda$. To solve this regularized problem we introduce a separate continuation parameter $\rho$, setting
\[
 G_\rho=1+\rho(G-1),\qquad R_\rho=\rho R,\qquad 0\leq\rho\leq1.
\]
At every $\rho$ the prescribed determinant is $R_\rho+\mu\geq\mu$. The preceding estimates are uniform in $\rho$. At $\rho=0$ we have $u=0$. Consider the set of $\rho$ admitting a solution with $N_8(u)<1$.

For $0<\beta<1$ the map $u\mapsto\F(X,L(X))$ is smooth from the periodic $C^{10,\beta}$ space with zero end values into $C^{8,\beta}$. At each smooth solution with $N_8(u)<1$, the linearization is a compact perturbation of the isomorphism $v\mapsto v_{tt}+a v_{ss}$. Indeed $\I$ preserves H\"older order, so the remaining terms map boundedly into $C^{9,\beta}$, which embeds compactly in $C^{8,\beta}$. By \eqref{coerc} the kernel is zero. The implicit function theorem gives openness, since $N_8$ is continuous in this topology. The requisite elliptic facts and the regularity of solutions are detailed in Appendix~\ref{app}.

For closedness take a sequence of such solutions with converging parameters. The uniform $C^3$ bound gives a subsequence converging in $C^{2,\beta}$. The limit solves the equation, and at fixed positive $\mu$ it is smooth by elliptic regularity. The bound $N_8\leq1/2$ passes to the limit by weak lower semicontinuity. Indeed, $a$ converges uniformly and has a common positive lower bound along the sequence, so the bounded derivatives in \eqref{energy} have the asserted distributional limits. This proves existence. The implicit function theorem, also at higher orders, gives smooth dependence on the parameters.

Having reached $\rho=1$, we may now let $\mu$ decrease to zero. The same compactness in $C^2$ and the uniqueness just proved give a continuous family on the closed parameter box. The unweighted estimates pass to the limit by weak compactness. In particular $u\in H^1_t H^8$ and $u_t\in H^1_t H^6$, so these functions are continuous in $t$ with values in $H^8$ and $H^6$, respectively. Equation \eqref{eq} and its time derivative then give \eqref{timebound}. The argument below uses the weighted estimates only for $\mu>0$.

\subsection{Control of the inclination}
For $\mu>0$ and a smooth solution of $\Lin w=g_1$ with zero end data we claim
\begin{equation}\label{lin3}
 N_3(w)\leq C\tau\norm{g_1}_{L^2_tH^3}.
\end{equation}
For $0\leq j\leq3$ commute $D^j$ through the equation. Besides $\Lin D^jw$, keep $ja_s\,D^{j+1}w$ on the left. Every other commutator is bounded in $L^2$ by $C N_3(w)$. For the integral term this follows by expanding
\[
 D^j\I w-\I D^jw
 =\sum_{i=1}^j \binom ji\int_0^t
 D^i\big(h_x(X,r)\big)D^{j-i}w(s,r)\dd r .
\]
Even after one more $s$ derivative the order on $w$ is at most $j$. Pair with $-D^jw$, integrate the extra drift by parts and use \eqref{small} and \eqref{coerc}. Summation and absorption of $C\tau N_3(w)^2$ prove \eqref{lin3}.

Apply this estimate for $\mu>0$ to $w=u_\alpha,u_\lambda$. The sources are respectively $-\Lin(t)$ and $-\partial_\lambda\F$ with $X,L$ held fixed in the latter derivative. Both are bounded in $L^2_tH^3$ by \eqref{lowest}--\eqref{timebound}. Equation \eqref{lin} now bounds $w_{tt}$ in $L^2_tH^1$ by a constant. Since $w_t$ has zero mean in time,
\[
 \norm w_{C_tH^3}\leq C\tau^2,\qquad
 \norm{w_t}_{C_tH^1}\leq C\tau .
\]
This gives the Lipschitz assertion in Proposition~\ref{strip}, first for $\mu>0$ and then by continuity for $\mu=0$.

\section{Prescription of the kernel line}\label{choice}

We work with the limits at $\mu=0$ from Proposition~\ref{strip}. We first choose the strip length uniformly for all trial pairs $(\alpha,\lambda)$, then keep that strip fixed while choosing the pair. Let $S(x,t)$ denote the inverse of $s\mapsto X(s,t)$ and put
\[
 U(x,t)=X_t(S(x,t),t),\qquad
 U_*=U(0,0),\qquad J_*=J(S(0,0),0).
\]
The direction to be prescribed is the line spanned by $(U_*,1)$. The norm of $dx-U_*dt$ at $p$ is $\sqrt{1+U_*^2}$. Thus \eqref{square} and \eqref{density} give the prescribed nonzero eigenvalue $c$ exactly when
\begin{equation}\label{tune}
 \lambda=c\,\frac{J_*}{1+U_*^2}.
\end{equation}

\begin{lem}\label{mon}
For all sufficiently small $\tau>0$, \eqref{tune} determines a Lipschitz function $\lambda(\alpha)\in[c/2,2c]$. With this choice, at each fixed $(x,t)$ the velocity $U(x,t)$ increases strictly with $\alpha$. The range of $U_*$ contains $[-1/8,1/8]$.
\end{lem}
\begin{proof}
Before imposing \eqref{tune}, both $U-\alpha$ and $J_*-1$ have supremum norm and Lipschitz constant in $(\alpha,\lambda)$ at most $C\tau$, uniformly in the point. Indeed the inverse $S$ changes by at most twice the change of $X$ at fixed $t$, by $J>1/2$. Use Proposition~\ref{strip} and the bounds on $u_{st}$ and $u_{ss}$ to evaluate $u_t,u_s$ at this moving label.

The right side of \eqref{tune} is consequently an $O(\tau)$ perturbation of $c/(1+\alpha^2)$, with Lipschitz constant $O(\tau)$ in $\lambda$. It maps the interval into itself and is a contraction there. The fixed point is Lipschitz in $\alpha$ with a uniform constant, by subtraction of the fixed point equations. After substitution, $U-\alpha$ still has size and Lipschitz constant at most $C\tau$. This proves both assertions about velocity.
\end{proof}

\begin{lem}\label{bad}
With $\tau$ fixed as in Lemma~\ref{mon} and $\lambda=\lambda(\alpha)$, all but at most countably many $\alpha$ have the following property. For each fixed $s$, on every open interval of $t$ on which $R(X(s,t),t)=0$, one has $R_{xx}(X(s,t),t)=0$ throughout.
\end{lem}
\begin{proof}
On such an interval $R_x=0$ by nonnegativity. If $R_{xx}>0$ anywhere, choose a rational time $t$ in the interval with $R_{xx}>0$. At the corresponding point $x=X(s,t)$, differentiation along the curve gives
\begin{equation}\label{only}
 U(x,t)=-R_{xt}(x,t)/R_{xx}(x,t).
\end{equation}
At each fixed $t$ the zeros of $R(\cdot,t)$ with $R_{xx}>0$ are isolated, hence countable. At each of these points \eqref{only} determines at most one $\alpha$ by Lemma~\ref{mon}. Taking the union over rational times proves the assertion.
\end{proof}

We call a pair $(\alpha,\lambda)$ \emph{admissible} if its limiting curves have the property in Lemma~\ref{bad}. No exceptions are needed if the Hessian of the original $R$ vanishes along every geodesic segment of zeros. Indeed a curve on an interval of zeros solves $X_{tt}=f(X,t,X_t)$ by \eqref{eq}. At a point with $R_{xx}>0$ the cutoff must be positive, so a shorter segment is a geodesic of the original metric. On this segment the Hessian of the extended $R$ is the original Hessian multiplied by the cutoff, a contradiction.

\section{Higher regularity on a fixed strip}\label{all}

We now keep both the strip and the pair $(\alpha,\lambda)$ fixed. We prove the following strengthening of Proposition~\ref{strip}.

\begin{prop}\label{smoothstrip}
For each admissible pair $(\alpha,\lambda)$, the solutions $u,L$ of Proposition~\ref{strip} are jointly smooth in $(s,t,\mu)$ on $\Omega_\tau\times[0,1]$. In particular,
\[
 (u,L)(\cdot,\cdot,\mu)\longrightarrow (u,L)(\cdot,\cdot,0)
 \quad\text{in }C^\infty(\Omega_\tau)\quad\text{as }\mu\downarrow0 .
\]
\end{prop}

The estimates in this section are uniform in $\mu$ but may depend on the pair and the strip. We first estimate derivatives in $s,t$ and then differentiate in $\mu$. The function $\lambda(\alpha)$ of Lemma~\ref{mon} is only known to be Lipschitz. No derivative of this function enters the proof.

\subsection{A weighted estimate along the conjugate curves}
For $v=D^m u$ the bound on $N_{m-1}(u)$ controls $\sqrt a\,v$ in $L^2$. To estimate the terms produced by differentiation, we need to replace $a$ in this weighted bound by coefficients which may be nonzero at individual zeros of $a$. The following lemma gives a sufficient condition in terms of intervals of zeros.

\begin{lem}\label{fiber}
Let $Y$ be a compact metric space, $I=[-\tau,\tau]$, and let $a,\omega$ be continuous on $Y\times I$, with $a\geq0$. For each $y$, suppose $\omega(y,\cdot)$ vanishes on every open interval where $a(y,\cdot)$ vanishes identically. For every $\epsilon>0$ there is $C_\epsilon$ such that for all $y$ and $v\in H^1_0(I)$,
\begin{equation}\label{fiberest}
 \int_I |\omega(y,t)|v^2\dd t
 \leq\epsilon\int_I |v'|^2\dd t+
 C_\epsilon\int_I a(y,t)v^2\dd t .
\end{equation}
\end{lem}
\begin{proof}
Otherwise choose a violating sequence with $C_\epsilon\to\infty$, normalized by $\int_I |v'|^2=1$. After passage to a subsequence $y_i\to y$ and $v_i\to v$ uniformly, by the bound $|v_i(t)-v_i(r)|\leq |t-r|^{1/2}$. Then $\int_I a(y,t)v^2\dd t=0$ but $\int_I |\omega(y,t)|v^2\dd t\geq\epsilon$. Wherever $v$ is nonzero, it is nonzero on an open interval on which $a(y,\cdot)=0$. There $\omega(y,\cdot)=0$, a contradiction.
\end{proof}

Take $Y=\T\times[0,1]$, $y=(s,\mu)$. The coefficients $a,a_{ss},B_s,q_s$ are continuous in $(y,t)$ by Proposition~\ref{strip}. At a zero of $a$ we have $P=P_x=0$ and
\begin{equation}\label{zero}
 a_{ss}=A P_{xx}J^2,\qquad B_s=2a_{ss},\qquad q_s=0.
\end{equation}
On an open interval of zeros, $\mu=0$ and $P_{xx}=G^2R_{xx}/\lambda^2=0$ by admissibility. Consequently \eqref{fiberest} applies with
\begin{equation}\label{bweight}
 \omega=|a_{ss}|+|B_s|+q_s^2 .
\end{equation}
Integration in $s$ gives, for any $v$ with zero end data,
\begin{equation}\label{gain}
 \int_{\Omega_\tau} \omega v^2\,\frac{\dd s\dd t}{2\tau}
 \leq\epsilon\E(v)^2+C_\epsilon\norm{\sqrt a\,v}^2 .
\end{equation}
For $v=D^m u$ with $\mu>0$ the last norm is bounded by $N_{m-1}(u)$. We may therefore choose $\epsilon$ after fixing $m$, without shortening the strip.

\subsection{Energy estimate for the differentiated equation}
We record the energy argument in a form that also applies to derivatives in $\mu$. Suppose $v$ has zero end values, $l=\I v+r$, and
\begin{equation}\label{top}
 \D(v,l)+m a_s v_s+
 \left[\tbinom m2 a_{ss}+mB_s\right]v-mq_s l=R_m
\end{equation}
for an integer $m\geq1$. For smooth functions satisfying this equation,
\begin{equation}\label{step}
 \E(v)\leq C_m\big(\norm{\sqrt a\,v}+\norm{R_m}+\norm r\big).
\end{equation}

Indeed, replace $l$ by $\I v+r$ and pair with $-v$. The terms containing $r$ cost at most $C_m\norm r\E(v)$, since the derivative on $r$ moves onto $qv$ by \eqref{qv}. The first term on the left now gives \eqref{coerc}. Integration by parts in the extra drift combines the next two terms into the integral of
\[
 \left[\frac{m(2-m)}2\,a_{ss}-mB_s\right]v^2 .
\]
The last term involving $\I v$ costs at most
\[
 m\norm{q_s v}\norm{\I v}\leq C_m\norm{q_s v}\E(v).
\]
Apply Young's inequality to this product and to the source terms. It follows that
\[
 \tfrac14\E(v)^2\leq C_m\left(\norm{R_m}^2+\norm r^2+
 \int_{\Omega_\tau}\omega v^2\,\frac{\dd s\dd t}{2\tau}\right).
\]
Choose $\epsilon$ in \eqref{gain} after $m$ is fixed. This gives \eqref{step} with no change of domain.

\subsection{The nonlinear equation}
We prove $N_m(u)\leq C_m$ by induction, starting with $m=8$. Suppose $m\geq9$ and $N_{m-1}(u)$ is bounded. Then
\begin{equation}\label{prev}
 \norm u_{C_tH^{m-1}}+\norm L_{C_tH^{m-1}}
 +\norm{u_t}_{L^2_tH^{m-1}}+\norm{u_t}_{C_tH^{m-3}}\leq C_m .
\end{equation}
For the last bound use \eqref{eq} in $L^1_t H^{m-3}$ and the zero mean of $u_t$, as before.

Set $v=D^m u$ and $l=D^m L$. Differentiating \eqref{density} gives $l=\I v+r$, with $\norm r\leq C_m$. In fact, after removing the term in which all derivatives fall on a single $X$, each factor has order at most $m-1$ and at most one has order $m-1$. No estimate for $r_s$ is required.

Write $\equiv$ for equality modulo an $L^2$ remainder bounded by $C_m$. Keeping all terms that could require a new estimate gives
\begin{align*}
 D^m(a u_{ss})&\equiv a v_{ss}+m a_s v_s+
 \tbinom m2 a_{ss}v+(D^m a)u_{ss},\\
 D^m(eJ^2)&\equiv 2eJv_s+2m(eJ)_s v+(D^m e)J^2,\\
 D^m(aJL_s)&\equiv aL_s v_s+m(aL_s)_s v+(D^m a)JL_s\\
 &\hspace{18mm}{}+q l_s+m q_s l,\\
 D^m f&\equiv f_x v+f_z v_t .
\end{align*}
Here $D^m a\equiv a_x v-2a l$ and $D^m e\equiv e_x v-2e l$. In the first three lines each omitted product has total order at most $m+2$ on $X,L$ and individual orders at most $m-1$. At most one order can exceed $m-2$. Bound that factor in $L^2_s$ and use \eqref{prev} for the others in $L^\infty$. In the last line an omitted product has at most one factor of order greater than $\lfloor m/2\rfloor$ in $s$. Put that factor in $L^2_tL^2_s$. The others are bounded pointwise by \eqref{prev}, since $\lfloor m/2\rfloor+1\leq m-3$.

Combining the four lines gives precisely \eqref{top} with $\norm{R_m}\leq C_m$. As $\norm{\sqrt a\,v}\leq\E(D^{m-1}u)$, the estimate \eqref{step} completes the induction. We have bounds for $u$ and $u_t$ in all spatial norms, uniformly in $t$. Equation \eqref{eq} solves for $u_{tt}$, and $L_t=h(X,t)$. Successively differentiating these two equations gives all mixed derivatives. Compactness and the uniqueness in Proposition~\ref{strip} now imply convergence to the solution at $\mu=0$ in $C^\infty$.

\subsection{Derivatives in the parameter}
First suppose $\Lin w=g_1$ with zero end values, where $g_1$ is uniformly bounded in every smooth norm. Then $w$ has the same property. Indeed \eqref{coerc} bounds $N_0(w)$. For the step from $m-1$ to $m$ commute $D^m$ with the equation, putting
\[
 v=D^m w,\qquad l=D^m(\I w),\qquad r=[D^m,\I]w .
\]
The commutator $r$ is bounded in $L^2$ by the preceding step, by the expansion used in \eqref{lin3}. In $a w_{ss}, B w_s,-q(\I w)_s$ retain respectively up to two, one and one derivatives on the coefficient. This gives exactly \eqref{top}. All other terms involve at most $m-1$ spatial derivatives of $w,w_t,\I w$ with bounded coefficients, apart from $D^m g_1$ itself. Since $\norm{\sqrt a\,v}\leq\E(D^{m-1}w)$, \eqref{step} bounds $\E(D^m w)$. This works from $m=1$ onwards, with $\binom{1}{2}=0$. Now \eqref{lin} bounds $w_{tt}$ in $L^2_tH^j$ for every $j$, so time integration bounds $w_t$ in $C_tH^j$. Recover further time derivatives from \eqref{lin} and $(\I w)_t=h_x(X,t)w$.

Now differentiate \eqref{eq}, with \eqref{density} substituted, $k$ times in $\mu>0$, keeping $\alpha,\lambda$ fixed. For $k\geq1$ the unknown $w=\partial_\mu^k u$ has zero end values and satisfies $\Lin w=g_k$. For instance, $g_1=-\partial_\mu\F$ with $X,L$ held fixed. In general every term of $g_k$ involves only parameter derivatives of order less than $k$, their space and time derivatives, and integrals as in \eqref{density}. Induction gives uniform bounds for every $k$. In each $C^j$ norm the bound for $k+1$ makes the derivative of order $k$ Lipschitz down to zero. The fundamental theorem of calculus identifies the limits as successive one-sided derivatives. This proves Proposition~\ref{smoothstrip}.

\section{Proofs of Theorems~\ref{main}--\ref{cod}}\label{return}

\begin{proof}[Proof of Theorem~\ref{cod}]
Fix an admissible pair $(\alpha,\lambda(\alpha))$ with $\lambda(\alpha)$ chosen by Lemma~\ref{mon}. At each $(t,\mu)$ the map $s\mapsto X(s,t)$ is an increasing lift of a circle diffeomorphism since $X_s=J>1/2$ and $X(s+2\pi,t)=X(s,t)+2\pi$. Its inverse $s=S(x,t)$ depends smoothly on $(x,t,\mu)$ by Proposition~\ref{smoothstrip} and the implicit function theorem. We suppress $\mu$ in the notation. On a rectangle about $p$ where the extended data agree with the given ones, set
\[
 U=X_t(S,t),\qquad b=\frac{\lambda\exp L(S,t)}{G(x,t)J(S,t)} .
\]
By Section~\ref{flow} the tensor in \eqref{square} is Codazzi and has determinant $R+\mu$ relative to $g$. Both terms in the square decomposition are nonnegative. At $p$ and $\mu=0$ we have
\[
 T_0(p)=\frac{\lambda}{J_*}(dx-U_*dt)^2 .
\]
Its nonzero eigenvalue is $c$ by \eqref{tune}. Lemmas~\ref{mon} and \ref{bad} give every slope near zero with at most countably many exceptions. Finitely many choices of axes cover the circle of lines in $T_p\Sigma$. The observation following Lemma~\ref{bad} proves the last assertion.
\end{proof}

\subsection{Exceptional directions}
Consider all pairs $(q,L_q)$ where $q$ belongs to an open geodesic segment of zeros of $R$, $L_q$ is its tangent line there and $\nabla^2R(q)\ne0$. Take their closure in the bundle of tangent lines, and let $\mathcal Z_p$ be its fiber at $p$.

Every $\ell\notin\mathcal Z_p$ is available in Theorem~\ref{cod}. Choose the $t$ axis tangent to $\ell$. There are a rectangle about $p$ and a cone $|dx/dt|<\delta$ in this chart containing no such pairs. Choose the cutoff used to extend $R$ with support inside the $x$-interval of this rectangle, then take $\tau$ small enough that $[-\tau,\tau]$ lies in its $t$-interval. Tune $\lambda$ and select the unique $\alpha$ with $U_*=0$. Then $|\alpha|\leq C\tau$ and $|U|\leq 2C\tau$ on the whole strip. For small $\tau$ any failure of admissibility would give precisely an excluded pair in the cone.

\begin{cor}\label{finite}
If the first nonzero Taylor term of $R$ at $p$ is a homogeneous polynomial $P_d$ of degree $d$, every line on which $P_d$ is nonzero is available in Theorem~\ref{cod}. In particular there are at most $d/2$ possible exceptions. The same holds for Theorem~\ref{family} with $R=K$.
\end{cor}
\begin{proof}
If $\ell\in\mathcal Z_p$, take a sequence of the indicated points tending to $p$, with unit tangent vectors tending to a unit vector $v$ on $\ell$. The $d$th derivative of $R$ along each unit speed geodesic is zero at the indicated point. Passing to the limit gives $\nabla^d R(p)(v,\ldots,v)=d!\,P_d(v)=0$. Each projective root of the nonnegative binary form $P_d$ has multiplicity at least two. The sum of the multiplicities is at most $d$.
\end{proof}

\subsection{Integration of the frame equations}
We give some details of the fundamental theorem of surfaces to make explicit the dependence on the ambient curvature. They also give the spacelike version with no change in the analytic argument. Let $\sigma$ be the squared length of the unit normal, $1$ in the Riemannian case and $-1$ in the spacelike case. For an immersion $F$ with unit normal $N$ write $E_i=dF(\partial_i)$ for its coordinate tangent vectors. We use the convention $T_{ij}=\langle\overline\nabla_i E_j,N\rangle$, where $\overline\nabla$ is the Levi-Civita connection of the ambient space form. Assume
\[
 K=\kappa+\sigma\detg T,\qquad
 \nabla_i T_{jk}=\nabla_j T_{ik}.
\]
Take coordinates orthonormal at $p$. In $\R^4$ prescribe the initial values $e_4,e_1,e_2,e_3$ at $p$ for the columns $F,E_1,E_2,N$, respectively. We integrate the system
\begin{equation}\label{frame}
 \partial_i F=E_i,\qquad
 \partial_i E_j=\Gamma^k_{ij} E_k+\sigma T_{ij}N-\kappa g_{ij}F,\qquad
 \partial_i N=-T_i{}^k E_k .
\end{equation}
The compatibility of the first equation is symmetry. In the commutator on $E_k$ the tangential coefficients vanish by
\[
 R^l{}_{kij}=\kappa(\delta_i^l g_{jk}-\delta_j^l g_{ik})
      +\sigma(T_i{}^lT_{jk}-T_j{}^lT_{ik}),
\]
which in dimension two is the displayed Gauss equation. The normal coefficient vanishes by Codazzi and the radial coefficient by $\nabla g=0$. On $N$ the same calculation uses Codazzi and the symmetry of $T$ and its square. Thus we may solve along the first coordinate axis and then along lines parallel to the second. Along each such line the differences between the two sides of the equations for $\partial_1$ satisfy a homogeneous linear system with zero initial data, by compatibility. Ordinary differential equations give smooth parameter dependence, including at $\kappa=0$.

Put $h_0=\operatorname{diag}(1,1,\sigma)$ on $\R^3$. For $\kappa\ne0$ the inner products of the columns in the form $h_0\oplus\kappa^{-1}dz^2$ are given by the block matrix $\operatorname{diag}(\kappa^{-1},g,\sigma)$. Indeed this matrix solves the induced linear system for the inner products with the prescribed initial value. Thus $F=(y,z)$ lies on the quadric $z^2+\kappa h_0(y,y)=1$. The sheet near $e_4$ has metric
\begin{equation}\label{model}
 h_0(dy,dy)+\frac{\kappa\, h_0(y,dy)^2}{1-\kappa h_0(y,y)}
\end{equation}
and curvature $\kappa$ by the Gauss equation of the quadric. At $\kappa=0$ equation \eqref{frame} gives $z=1$, and the first three components satisfy the ordinary flat frame equations with metric $h_0$. This proves that $y$ describes the required immersion in all cases.

The factor $\kappa^{-1}$ enters only in the verification of the inner products away from zero. Both \eqref{frame} and the metric \eqref{model} are smooth at $\kappa=0$. By the geodesic equation the exponential map at $y=0$ depends smoothly on $\kappa$, and its derivative at the zero vector is the identity for each $\kappa$. The inverse function theorem with parameters therefore gives normal coordinates depending smoothly on $\kappa$ on a common neighborhood.

On a common small convex rectangle the differential of the first two components of $y$ differs from the identity by less than $1/2$ in operator norm, uniformly over the compact parameter interval. Integration along line segments gives a lower Lipschitz bound of $1/2$ for that projection. Hence the immersions are embeddings there.

\begin{proof}[Proof of Theorems~\ref{family} and \ref{main}]
If $K(p)=0$, apply Theorem~\ref{cod} with $R=K$. Set $\kappa=-\mu$ and $\sigma=1$. Then $\kappa+\detg T_\mu=K$ and the frame construction gives the required isometric embeddings $F_{-\mu}$ with second fundamental forms $T_\mu$. In the normal coordinates just described,
\[
 F_{-\mu}\longrightarrow F_0\quad\text{in }C^\infty_{\mathrm{loc}}
 \quad\text{as }\mu\downarrow0
\]
on one neighborhood of $p$. Indeed, joint smoothness of $T_\mu$ passes through \eqref{frame} to the normalized embeddings. This gives Theorem~\ref{family} and, by taking the Euclidean member, Theorem~\ref{main} at a zero of $K$.

If $K(p)>0$, extend $R=K$ by interpolation to a positive constant outside a smaller chart. There are no zeros, so every allowed pair $(\alpha,\lambda)$ is admissible. Propositions~\ref{strip} and~\ref{smoothstrip} give the same smooth dependence, and the reconstruction of $T_\mu$ and integration of the frame proceed as above.
\end{proof}

\section{Consequences and examples}\label{applications}

\subsection{Spacelike realizations}
Let $K\leq\Lambda$ near $p$ and $K(p)=\Lambda$. Then there are smooth local spacelike isometric embeddings in Lorentzian three-dimensional space forms of curvature $\Lambda+\mu$, smooth for $0\leq\mu\leq\eta$ on a common neighborhood. The prescription at $\mu=0$ is that of Theorem~\ref{cod}. Indeed $R=\Lambda-K$ gives $K=\Lambda+\mu-\detg T_\mu$, so take $\sigma=-1$ in \eqref{frame}. In particular $K\leq0$ and $K(p)=0$ give a local spacelike embedding in Minkowski three-space. The change of sign in the Gauss equation is essential here.

The same construction solves a local constraint problem. In spatial dimension two, write the Einstein constraints with zero momentum density in the convention
\begin{align*}
 2K+(\tr_g T)^2-|T|_g^2&=2\Lambda+16\pi\mathfrak g\,\varrho,\\
 \nabla^i T_{ij}-\nabla_j\tr_gT&=0 ,
\end{align*}
where $\mathfrak g>0$ is the coupling constant. The difference of squares is $2\detg T$. In an orthonormal frame the two components of the second equation are, up to signs, the two components of Codazzi. Thus given $g$ and a smooth energy density $\varrho$, the conditions
\[
 R=\Lambda+8\pi\mathfrak g\,\varrho-K\geq0,\qquad R(p)=0
\]
suffice to solve the constraints locally with the prescription in \eqref{goal} at $\mu=0$. Positive $\mu$ increases the cosmological constant by $\mu$ at fixed density.

\subsection{The planar Monge--Amp\`ere equation}\label{planarfamily}
The proof of Theorem~\ref{planar} applies to the entire family in Theorem~\ref{cod} on a common disk. Normalizing $w_\mu(p)=0$ and $Dw_\mu(p)=0$, we have
\[
 w_\mu(p+h)=\int_0^1(1-t)\,T_\mu(p+th)(h,h)\dd t .
\]
This formula gives joint smoothness up to $\mu=0$. The convex functions $w_\mu$ satisfy
\[
 \det D^2w_\mu=R+\mu,\qquad D^2w_0(p)=c\,\nu^\flat\otimes\nu^\flat .
\]
Here $G=1$ and $L=0$ in the chart. Fix $\mu$ and write $w=w_\mu$. From $w_{xx}=b$ and $w_{xt}=-bU$ we obtain
\[
 \partial_s[w_x(X,t)]=bJ=\lambda,\qquad
 \partial_t[w_x(X,t)]=bX_t-bU=0.
\]
Let $s_{*,\mu}$ denote the label with $X(s_{*,\mu},0)=0$. Since $Dw_\mu(p)=0$,
\[
 \partial_x w_\mu(X(s,t),t)=\lambda(s-s_{*,\mu}).
\]
Thus, up to an affine change of the first coordinate, $(x,t)\mapsto(s,t)$ is the change of variables in the partial Legendre transform. The freedom to choose boundary values is important. The proof gives no regularity assertion for arbitrary Dirichlet data.

\subsection{Resonance for a prescribed chord slope}\label{resonance}
For arbitrarily short strips the choice $\alpha=0$ can give a limit that fails to be smooth on the closed strip even when the vertical kernel line is locally realizable. Take $G=1$, $c=1$ and
\[
 R(x,t)=\frac{x^2}{2\cos^2 t}+x^4
\]
near the origin, with an even cutoff in $x$ as in Section~\ref{flow}. The vertical kernel is realized locally by an analytic solution of $w_{tt}=(R+w_{xt}^2)/w_{xx}$ with $w(x,0)=x^2/2$ and $w_t(x,0)=0$, by the Cauchy--Kowalevski theorem.

For the strip problem set $\alpha=0$, $\lambda=\sec\tau$ and $\mu=0$. For each sufficiently large odd $m$ take
\[
 \omega_j^2=\tfrac12(j+1)(j+2),\qquad \tau=\frac{\pi}{2\omega_m}.
\]
Consider the limit in Proposition~\ref{strip}. By uniqueness $-X(-s,t)=X(s,t)$, so the central curve lies in the zero set. Near this curve \eqref{div} reads
\[
 X_{tt}+\lambda^{-2}\partial_s^2
 \left(\frac{X^3}{6\cos^2 t}+\frac{X^5}{5}\right)=0.
\]
Thus $H(t)=X_s(0,t)$ satisfies $H''+H^3/(\lambda^2\cos^2 t)=0$ with $H(\pm\tau)=1$. To justify this at the available regularity, divide the equation by $s$ and pass to the limit in distributions in $t$, using $X\in C^2$. Hence $H=\lambda\cos t$. Indeed this solves the equation, and the difference solves a homogeneous linear Dirichlet equation with bounded potential since $1/2<H<2$, giving uniqueness for small $\tau$ by Poincar\'e's inequality. In particular \eqref{tune} holds.

Suppose now that $X$ is smooth up to both ends of the strip. Write $y_j(t)=\partial_s^jX(0,t)/j!$. For odd $3\leq j\leq m$ put $Y=\sum_{1\leq i<j}y_i(t)s^i$. Comparing Taylor coefficients gives
\[
 -y_j''-\omega_j^2y_j
 =\frac{(j+1)(j+2)}{\lambda^2}[s^{j+2}]
 \left(\frac{Y^3}{6\cos^2 t}+\frac{Y^5}{5}\right),
 \qquad y_j(\pm\tau)=0,
\]
where the brackets extract a coefficient. The term $\omega_j^2y_j$ comes from $3H^2 y_j$ in the cubic since $H=\lambda\cos t$. For $j<m$ the Dirichlet Green function is positive in the interior since $\omega_j<\pi/(2\tau)$. Inductively $y_j>0$ there. Indeed all contributions on the right are nonnegative and the quintic contains a positive multiple of $H^4 y_{j-2}$. At $j=m$ the right side is therefore still positive, whereas the left side is orthogonal to $\cos(\omega_m t)$. This is impossible.

For the same strip every nonzero $\alpha$ in \eqref{range}, with $\lambda$ tuned by \eqref{tune}, gives a smooth limit. Indeed, $U(0,t)=0$ for the symmetric solution, so Lemma~\ref{mon} gives $U(0,t)\ne0$ for every other slope. Thus no curve can follow the only line of quadratic zeros in a period.

\subsection{A zero of infinite order surrounded by quadratic zeros}\label{circles}
In coordinates $(x,t)$ let $r^2=x^2+t^2$ and set
\[
 R=e^{-1/r^2}\sin^2(1/r^2)\quad(r>0),\qquad R(0)=0 .
\]
The exponential dominates every inverse power of $r$, so $R$ is smooth and flat at the origin. It vanishes quadratically on infinitely many shrinking circles. Solve $G_{xx}+RG=0$ with $G(0,t)=1$, $G_x(0,t)=0$. On a small disk $G>0$ and $dx^2+G^2dt^2$ has curvature $-G_{xx}/G=R$. The Hessian of $r^2$ is positive definite at the origin and hence on a smaller disk. Its restriction to a nonconstant geodesic is strictly convex, so no open geodesic segment can lie on a level circle. For each prescribed kernel line we therefore obtain an embedding on a neighborhood meeting infinitely many such circles.

\subsection{Limits of the admissibility criterion}\label{annuli}
For any countable set of lines through the origin we can arrange, even with $R=K$, that each line fails the criterion of Lemma~\ref{bad} on every sufficiently short strip. The scale may depend on the line. This leaves open whether the corresponding kernels can always be realized locally.

Suppose a geodesic through $p$ lies in $\{R=0\}$ and has points with $\nabla^2R\ne0$ arbitrarily close to $p$. We claim that if the kernel at $p$ is tangent to the geodesic, it stays tangent along a short segment. This is a direct consequence of Codazzi, even for the $C^1$ tensor $T=T_0$ obtained from the $C^2$ limit in Proposition~\ref{strip}.

Let $Y$ be the unit tangent to the geodesic and $W$ a parallel unit normal within the surface. Write $m=T(Y,W)$ and $b_\perp=T(W,W)$. Near $p$ we have $b_\perp>0$ and $T(Y,Y)=m^2/b_\perp$. Differentiate $\detg T=R$ in the $W$ direction and use $dR=0$ on the geodesic. Codazzi then gives
\[
 \frac{dm}{dr}=(\nabla_W T)(Y,Y)
 =m\left(\frac{2}{b_\perp}(\nabla_W T)(Y,W)
         -\frac{m}{b_\perp^2}(\nabla_W T)(W,W)\right),
\]
where $r$ denotes arclength. Thus $m(p)=0$ forces $m=0$ along the segment, proving the claim.

Since $V$ spans the kernel wherever $R=0$ at $\mu=0$, the conjugate curve through $p$ must follow this geodesic. Wherever $\nabla^2R\ne0$ on the segment, its kernel is the tangent line since $dR=0$ along the segment. Thus $R_{xx}>0$ there by transversality, precluding admissibility on any shorter strip.

We can prescribe any smooth $K$ near zero with radial lines geodesic. Set
\[
 g=dr^2+H^2d\theta^2,\qquad H_{rr}+KH=0,\qquad H(0,\theta)=0,\quad H_r(0,\theta)=1 .
\]
For $q=r(\cos\theta,\sin\theta)$, $h(s,q)=H(sr,\theta)/r$ solves $h_{ss}=-|q|^2K(sq)h$ with initial data $(0,1)$. Smooth dependence and two integrations give $h(1,q)=1+r^2A(q)$ with $A$ smooth. Hence $g$ is smooth at zero as it differs from the Euclidean metric by $(2A+r^2A^2)(x\,dt-t\,dx)^2$ in Cartesian coordinates. Its curvature is $-H_{rr}/H=K$ off zero and hence $K$ throughout.

For distinct angles $\theta_j$ modulo $\pi$ and $0\leq\chi\in C^\infty_c((1/2,1))$ nonzero, take
\[
 K=\sum_{n\ge1} e^{-4^n}\chi(2^nr)\prod_{j=1}^n\sin^2(\theta-\theta_j).
\]
Cartesian derivatives of order $k$ of the $n$th term are bounded by $C_k e^{-4^n}2^{nk}n^k$, so $K$ is smooth and flat at zero. On the $j$th diameter $K=0$ for $r<2^{-j}$, with transverse quadratic vanishing wherever $\chi(2^nr)>0$ for $n\ge j$. The lines may be dense. For $m$ distinct lines the product of the squares of their defining linear forms gives $K$ of order $d=2m$ and forces all $d/2$ possible exclusions of Corollary~\ref{finite} for this criterion.

\appendix
\section{The elliptic Dirichlet problem used in Section~\ref{low}}\label{app}

We use elliptic existence theory for the continuation in $\rho$ at fixed $\mu>0$. Here we give the precise statements we use and sketches of their proofs. In this appendix constants may deteriorate as the lower bound of $a$ in \eqref{ellipticity} tends to zero. The estimates used to pass to the limit were proved directly in Sections~\ref{low} and~\ref{all}. References to Gilbarg and Trudinger \cite{GT} are to the reprint of the second edition.

\subsection{The local operator}
Fix $0<\beta<1$, $k\geq0$ an integer and $\tau>0$. Let $C^{j,\beta}$ denote the ordinary H\"older space on the closed cylinder, and write $C^{j,\beta}_D$ for the subspace with zero values at the two ends. There is no condition on normal derivatives. If $a\in C^{k,\beta}$ and $0<\delta\leq a\leq\delta^{-1}$, the following map is an isomorphism.
\begin{equation}\label{iso}
 P_a:C^{k+2,\beta}_D\longrightarrow C^{k,\beta},\qquad
 P_av=v_{tt}+a v_{ss}.
\end{equation}
In particular
\begin{equation}\label{schauder}
 \norm v_{C^{k+2,\beta}}
 \leq C\big(\norm{P_a v}_{C^{k,\beta}}+\norm v_{C^0}\big)
\end{equation}
with $C$ depending only on $k,\beta,\tau,\delta$ and a bound for $\norm a_{C^{k,\beta}}$. A $C^{2,\beta}$ solution with right hand side in $C^{k,\beta}$ has the asserted higher regularity.

To place \eqref{iso} literally in the setting of \cite{GT}, use the diffeomorphism
\[
 (s,t)\longmapsto e^t(\cos s,\sin s).
\]
The cylinder becomes a smooth closed annulus. In the plane write $Z=y_1\partial_{y_1}+y_2\partial_{y_2}$ and $W=-y_2\partial_{y_1}+y_1\partial_{y_2}$. The operator becomes $Z^2+aW^2$. Its principal symbol has eigenvalues $|y|^2$ and $a|y|^2$ and its zero order term vanishes. The global estimate is \cite[\S6.2, Theorem~6.6, p.~98]{GT}, solvability is \cite[\S6.3, Theorem~6.14, p.~107]{GT}, and higher regularity follows from \cite[\S6.4, Theorem~6.19, pp.~111--112]{GT}.

\subsection{The Schauder estimate}
We outline the proof of \eqref{schauder}, beginning with the case $k=0$.

\smallskip
\noindent\emph{Constant coefficients.}
Freeze $a$ and rescale the tangential coordinate to obtain the Laplacian. On an interior disk subtract a Newtonian potential of the right hand side, localized to a slightly larger disk. The second derivatives of the logarithmic kernel are homogeneous of degree $-2$ off the origin and have circular mean zero. In computing the second derivative of the potential, subtract the value of the source at the evaluation point in the singular integral, retaining the local multiple of the source from the small boundary circle. For points a distance $r$ apart the near integrals are bounded, up to the H\"older seminorm of the source, by
\[
 C\int_0^{3r}\rho^{\beta-1}\dd\rho\leq C_\beta r^\beta .
\]
In the far integral take the difference of the kernels, bounded by $Cr\rho^{-3}$. The bound is $Cr\int_{2r}^\infty\rho^{\beta-2}\dd\rho\leq C_\beta r^\beta$. The harmonic remainder is estimated by the mean value formula. See \cite[\S4.3, Theorem~4.6 and \S6.1, Lemma~6.1]{GT}.

At a flat end with homogeneous boundary data integrate over the half-disk using the half-plane Green kernel $\Gamma(x-y)-\Gamma(x-y^*)$, where $\Gamma$ is the fundamental solution and $y^*$ the reflection of $y$ in the end. This is twice the potential on the half-disk minus the full-disk potential of the even extension of the source. For second derivatives with a tangential index the same cancellation estimates hold on the half-disk. In the integration by parts for the constant part of the source, use the tangential index for the boundary derivative. The flat face contributes zero, leaving only the distant semicircle. Recover the pure normal derivative from the equation. The harmonic remainder has zero trace on the flat face and can be reflected oddly. An odd extension of the source itself could be discontinuous. See \cite[\S4.4, Lemma~4.10 and Theorem~4.11, pp.~64--65, and \S6.2, Lemma~6.4]{GT}.

\smallskip
\noindent\emph{Variable coefficients.}
On a disk or half-disk of radius $r$ use the scaled norm in which a derivative of order $j$ is multiplied by $r^j$ and its H\"older seminorm by $r^{j+\beta}$. Move $(a-a_0)v_{ss}$ to the right, where $a_0$ is the value at the center. The scaled $C^{0,\beta}$ norm of $a-a_0$ is bounded by $2r^\beta[a]_\beta$. Thus the coefficient of the local second derivative norm can be made arbitrarily small. Cover the cylinder by the smaller concentric disks and half-disks, controlling pairs of points separated by at least a fixed fraction of $r$ by supremum norms. Absorb the small multiple of the highest norm and use interpolation for the lower derivatives. This proves \eqref{schauder} for $k=0$.

\smallskip
\noindent\emph{Higher derivatives.}
Take tangential difference quotients in $s$. They still vanish at both ends. For example, with $\delta_h v=(v(s+h,t)-v(s,t))/h$ and $g_1=P_av$,
\[
 P_a\delta_h v=\delta_h g_1-(\delta_h a)v_{ss}(s+h,t).
\]
For $a,g_1\in C^{1,\beta}$ the right side is uniformly $C^{0,\beta}$. The estimate and compactness yield $v_s\in C^{2,\beta}$, retaining the same H\"older bound by passage to the limit in the difference inequalities. Now $v_{tt}=g_1-a v_{ss}$ supplies the missing normal derivative. Repeat with higher tangential derivatives and recover derivatives with successively more normal indices from the equation. This proves both regularity and the estimate for general $k$.

\subsection{Solvability of the linear Dirichlet problem}
For zero boundary values the weak maximum principle, or comparison with $\frac12(\tau^2-t^2)\norm{P_av}_\infty$, gives
\[
 \norm v_\infty\leq \tfrac12\tau^2\norm{P_av}_\infty .
\]
For example one can add a strictly positive multiple of $\tau^2-t^2$ to the upper barrier, rule out a positive interior maximum of the difference by the second derivative test, and let the multiple decrease to zero. Thus \eqref{schauder} gives a uniform inverse estimate along $a_\theta=1+\theta(a-1)$. At $\theta=0$ the operator is the planar Laplacian multiplied by $|y|^2$ in the annulus. One can see solvability directly on the cylinder. For sources that are trigonometric polynomials in $s$ solve the finitely many equations $v_n''-n^2v_n=g_n$ with zero end values. For a $C^{0,\beta}$ source take the Fej\'er means in $s$. These are averages of translates, converge uniformly, and have uniformly bounded $C^{0,\beta}$ norm. By \eqref{schauder} the solutions subconverge in $C^2$, and the limit inherits the H\"older bound. Higher regularity follows as above. The inverse estimate carries solvability to $\theta=1$. Indeed a change in $\theta$ of size less than the reciprocal of the product of the inverse bound and the norm of $(a-1)\partial_s^2$ gives an invertible perturbation by a Neumann series. Finitely many such steps suffice. This is the continuity method \cite[Theorem~6.8]{GT}.

\subsection{The integral term and nonlinear continuation}
The integration operator $v\mapsto\int_0^t \psi(s,r)v(s,r)\dd r$ is bounded on $C^{j,\beta}$ for $\psi\in C^{j,\beta}$. Pure $s$ derivatives pass through the integral and a $t$ derivative evaluates the integrand. The H\"older estimate follows by comparing the two intervals of integration and the integrands on their overlap. Thus at a smooth solution $\Lin-P_a$ maps $C^{k+2,\beta}_D$ boundedly to $C^{k+1,\beta}$. Its map into $C^{k,\beta}$ is compact by Arzel\`a--Ascoli and interpolation. Integration is in $t$ and gives no gain of derivatives in $s$.

Composing with $P_a^{-1}$ reduces the problem to $I+C$ for a compact operator $C$ on a Banach space. Injectivity suffices for invertibility \cite[\S5.3, Theorem~5.3]{GT}. To recall the argument, failure of a lower bound would yield unit vectors $v_j$ with $v_j+Cv_j\to0$. Compactness then gives a convergent subsequence and a nonzero kernel element. The lower bound makes the ranges of all powers closed. If $I+C$ were not onto, these ranges would decrease strictly by injectivity. Choose a unit vector $v_j$ in each range at distance at least $1/2$ from the next. For $i<j$, $Cv_i-Cv_j$ equals $-v_i$ modulo the next range after the $i$th, contradicting compactness. In Section~\ref{low} injectivity follows from \eqref{coerc}.

Finally the nonlinear map is smooth on the indicated H\"older spaces by the product rule, Taylor's formula for the smooth coefficient functions and bounded integration.

Write it as $\Phi(u,\rho)$ and let $Q$ be the inverse of its $u$ derivative at a solution. On a small closed ball about that solution,
\[
 u\longmapsto u-Q\Phi(u,\rho)
\]
has derivative of norm less than $1/2$ and maps the ball into itself for nearby $\rho$. Its unique fixed point varies smoothly by differentiating the fixed point equation, whose linear left side is invertible by a Neumann series. This is the implicit function theorem in \cite[\S17.2, Theorem~17.6]{GT}. The same proof allows several parameters. For the regularity used at closedness, if $u\in C^{j,\beta}$, $j\geq2$, then $L,a\in C^{j,\beta}$, and the right side of $P_a u=f-eJ^2+aJL_s$ belongs to $C^{j-1,\beta}$. Applying \eqref{iso} gains one derivative. Iteration gives smoothness up to both ends.

\renewcommand{\bibliofont}{\small}


\begin{thebibliography}{99}

\bibitem{CH}
T.~Chen and Q.~Han, \href{https://doi.org/10.3934/dcds.2016.36.653}{\emph{Smooth local solutions to Weingarten equations and $\sigma_k$-equations}}, Discrete Contin. Dyn. Syst. \textbf{36} (2016), 653--660.

\bibitem{Dask}
P.~Daskalopoulos, \emph{The regularity of solutions in degenerate geometric problems}, Surv. Differ. Geom. \textbf{19} (2014), 83--110.

\bibitem{DZ}
Q.~Ding and Y.~Zhang, \href{https://camath.fudan.edu.cn/cambcn/ch/reader/view_abstract.aspx?file_no=20B209&flag=1}{\emph{Local isometric embeddings of surfaces into a 3-space}}, Chinese Ann. Math. Ser.~B \textbf{20} (1999), 215--222.

\bibitem{GT}
D.~Gilbarg and N.~S.~Trudinger, \href{https://doi.org/10.1007/978-3-642-61798-0}{\emph{Elliptic Partial Differential Equations of Second Order}}, Classics in Mathematics, Springer, Berlin, 2001, reprint of the 1998 edition.

\bibitem{GL}
P.~Guan and Y.~Y.~Li, \href{https://doi.org/10.4310/jdg/1214454874}{\emph{The Weyl problem with nonnegative Gauss curvature}}, J. Differential Geom. \textbf{39} (1994), 331--342.

\bibitem{GS}
P.~Guan and E.~Sawyer, \href{https://doi.org/10.1090/S0002-9947-09-04640-6}{\emph{Regularity of subelliptic Monge--Amp\`ere equations in the plane}}, Trans. Amer. Math. Soc. \textbf{361} (2009), 4581--4591.

\bibitem{HH}
Q.~Han and J.-X.~Hong, \href{https://doi.org/10.1090/surv/130}{\emph{Isometric Embedding of Riemannian Manifolds in Euclidean Spaces}}, Math. Surveys Monogr. \textbf{130}, Amer. Math. Soc., Providence, RI, 2006.

\bibitem{HHL}
Q.~Han, J.-X.~Hong and C.-S.~Lin, \href{https://doi.org/10.4310/jdg/1090426772}{\emph{Local isometric embedding of surfaces with nonpositive Gaussian curvature}}, J. Differential Geom. \textbf{63} (2003), 475--520.

\bibitem{HZ}
J.-X.~Hong and C.~Zuily, \href{https://doi.org/10.1007/BF01388988}{\emph{Existence of $C^\infty$ local solutions for the Monge--Amp\`ere equation}}, Invent. Math. \textbf{89} (1987), 645--661.

\bibitem{LS}
S.~Li and X.~Su, \emph{On the degenerate Weyl problem on isometric immersions}, preprint (2026), \href{https://arxiv.org/abs/2609.28905v1}{\mbox{arXiv:2609.28905v1}}.

\bibitem{Lin}
C.-S.~Lin, \href{https://doi.org/10.4310/jdg/1214439563}{\emph{The local isometric embedding in $\R^3$ of 2-dimensional Riemannian manifolds with nonnegative curvature}}, J. Differential Geom. \textbf{21} (1985), 213--230.

\bibitem{NY}
N.~Nadirashvili and Y.~Yuan, \href{https://doi.org/10.1007/s00526-007-0140-7}{\emph{Improving Pogorelov's isometric embedding counterexample}}, Calc. Var. Partial Differential Equations \textbf{32} (2008), 319--323.

\bibitem{O}
OpenAI, \href{https://github.com/openai/math/tree/main/preprints/A-Smooth-Metric-with-No-Local-Isometric-Immersion-into-Three-Space-September-24-2026}{\emph{A smooth metric with no local isometric immersion into three-space}}, preprint, 24 September 2026.

\bibitem{SW}
E.~T.~Sawyer and R.~L.~Wheeden, \href{https://math.mcmaster.ca/~sawyer/Publications/amperei.pdf}{\emph{Regularity of degenerate Monge--Amp\`ere and prescribed Gaussian curvature equations in two dimensions}}, Potential Anal. \textbf{24} (2006), 267--301.

\bibitem{ST}
Y.~Shi and L.-F.~Tam, \emph{Positivity of Brown--York mass with quasi-positive boundary data}, Pure Appl. Math. Q. \textbf{15} (2019), 967--982.

\bibitem{TW}
N.~S.~Trudinger and X.-J.~Wang, \href{https://maths-people.anu.edu.au/~wang/publications/MA.pdf}{\emph{The Monge--Amp\`ere equation and its geometric applications}}, Handbook of Geometric Analysis, Vol.~I, Int. Press, 2008, 467--524.

\bibitem{Z}
C.~Zuily, \href{https://www.numdam.org/item/SEDP_1986-1987____A8_0/}{\emph{Existence locale de solutions $C^\infty$ pour l'\'equation de Monge--Amp\`ere r\'eelle (d'apr\`es J.~Hong et C.~Zuily)}}, S\'eminaire \'Equations aux d\'eriv\'ees partielles, \'Ecole Polytechnique (1986--1987), Exp.~IX, 1--8.

\end{thebibliography}
\end{document}